\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,needspace}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{174D87}
\usepackage[colorlinks=true,allcolors=linkblue,breaklinks=true,
 pdftitle={Independent Lambert sums over prescribed prime classes},
 pdfauthor={twinheterodox}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\w}{\boldsymbol\omega}
\newcommand{\kk}{\mathbf k}
\newcommand{\dist}{\operatorname{dist}}
\title{Independent Lambert sums over prescribed prime classes}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let \(\mathcal P\) be any infinite set of primes and fix an integer
\(b\ge2\). For each \(j\ge1\), let \(L_j\) be the sum of \(1/(b^m-1)\)
over products \(m\) of exactly \(j\) distinct primes from \(\mathcal P\).
We prove that \(1,L_1,L_2,\ldots\) are linearly independent over \(\Q\).
For finitely many disjoint prime sets satisfying a lower bound on the
growth of their reciprocal sums, we also prove independence with \(1\)
as the number of factors from each set varies. In particular, at base
two, splitting pairs of distinct odd primes by their unordered residues
modulo four gives three sums, for \((1,1)\), \((1,3)\), and \((3,3)\),
that are linearly independent with \(1\). The mixed pair gives the
irrationality of \(\sum_{p<q,\,pq\equiv3\bmod4}1/(2^{pq}-1)\).
\end{abstract}

\section{Which primes occur in the product?}
The sum of \(1/(2^{pq}-1)\) over all pairs of distinct primes \(p<q\)
is irrational \cite[Theorem~1]{products}. What happens if we keep only
the products \(pq\equiv3\pmod4\)? The exponents now begin \(15,35,39,51,55\).
Knowing the sum over all pairs leaves the irrationality of this subseries
undecided. We prove that it is irrational.

In fact the two factors carry more information than their product modulo four.
Split the odd primes into the classes \(1\) and \(3\) modulo four.
Let \(L_{11},L_{13},L_{33}\) be the sums of \(1/(2^{pq}-1)\) according
as the two primes lie in the first class, in different classes, or in
the second class. Each unordered pair of distinct primes is counted once.
Then \(L_{13}\) is the sum in our opening question. Both \(L_{11}\)
and \(L_{33}\) use exponents congruent to \(1\) modulo four. We prove
that \(1,L_{11},L_{13},L_{33}\) are linearly independent over \(\Q\).
For instance, \(L_{11}-L_{33}\) is irrational.

The same distinction can be made for any number of prime factors.
Let \(\mathcal C_1,\ldots,\mathcal C_r\) be disjoint sets of primes.
For a vector \(\kk=(k_1,\ldots,k_r)\) of nonnegative integers, let
\(A_{\kk}\) consist of the squarefree positive integers having exactly
\(k_i\) prime factors from \(\mathcal C_i\) for each \(i\), and all of
whose prime factors belong to these sets. For an integer \(b\ge2\), put
\[
 L_{\kk}(b)=\sum_{m\in A_{\kk}}\frac{1}{b^m-1},\qquad
 H_i(x)=\sum_{\substack{p\le x\\p\in\mathcal C_i}}\frac1p .
\]
In the opening sum \(L_{13}=L_{(1,1)}(2)\), each product uses one prime
from each class. For a reduced class modulo \(D\), the prime number theorem
in arithmetic progressions gives \(H_i(x)\sim(\log\log x)/\varphi(D)\)
by partial summation. A much smaller prime supply suffices.

\begin{theorem}\label{th:main}
For every fixed integer \(b\ge2\), the numbers \(1\) and
\(L_{\kk}(b)\), for all \(\kk\ne\mathbf0\), are linearly independent
over \(\Q\) in each of the following cases.
\begin{enumerate}
\item\label{item:one} There is just one class and it is any infinite
set of primes.
\item\label{item:many} There are finitely many disjoint classes, and
for some \(\delta>0\), all sufficiently large \(x\), and every \(i\),
\begin{equation}\label{eq:supply}
 H_i(x)\ge\delta\log\log\log x .
\end{equation}
\end{enumerate}
\end{theorem}

In particular, take \emph{any} infinite list of primes. Form one sum over
the primes on the list, another over their distinct pair products,
another over their distinct triple products, and so on. No nonzero
rational combination of these sums is rational.

For several classes, positive lower relative density among the primes
suffices by partial summation. To see the reach of \eqref{eq:supply} beyond this
case, write \(p_j\) for the \(j\)-th prime. Take the primes with indices
\(\lfloor n\sqrt{\log\log n}\rfloor\) for all sufficiently large integers
\(n\). These indices are eventually strictly increasing and have density
zero. The prime number theorem gives
\(p_{\lfloor n\sqrt{\log\log n}\rfloor}\sim n\log n\sqrt{\log\log n}\).
Summing reciprocals gives \(H(x)\sim2\sqrt{\log\log x}\). Taking the
even and the odd indices \(n\) in this construction separately gives
two disjoint examples satisfying \eqref{eq:supply}.

\begin{corollary}\label{cor:residues}
Fix an integer \(D\ge2\) and a base \(b\ge2\). For \(j\ge1\) and
each reduced residue \(a\bmod D\), sum \(1/(b^m-1)\) over squarefree
\(m\equiv a\bmod D\) with exactly \(j\) prime factors. All these sums,
as both \(a\) and \(j\) vary, are linearly independent over \(\Q\) with \(1\).
\end{corollary}
\begin{proof}
Use the reduced prime classes modulo \(D\) in Theorem~\ref{th:main}.
Each count vector specifies both \(j\) and the product residue \(a\).
Thus each sum in the corollary is a finite sum of different
\(L_{\kk}(b)\), and the sets of vectors for different \((j,a)\) are
disjoint. To obtain a vector for any \((j,a)\), take \(j-1\) primes
congruent to \(1\) and one congruent to \(a\), all distinct. Expanding a rational relation
now forces every coefficient to vanish.
\end{proof}

For \(D=4\) and \(j=2\) the corollary gives the two sums grouped by
their product residue. Theorem~\ref{th:main} itself gives the finer
three-way split in the opening paragraph.

\paragraph{Prior results.}
Erd\H{o}s and Graham asked whether every infinite set of positive exponents
gives an irrational sum at base two \cite[p.~62, (iii)]{eg}.
For prime exponents Pratt proved a conditional result at every integer
base \cite[Theorem~1.3]{pratt}. Tao and Ter\"av\"ainen proved the base-two
case unconditionally and described the extension to other integer bases
\cite[Theorem~1.3 and the discussion following it]{tt}. For prime
exponents, we previously proved that the base-two sums over the reduced
residue classes of any fixed modulus \(D\ge2\), together with \(1\), are
linearly independent over \(\Q\) \cite[Theorem~1(ii)]{classes}.
Jha's theorem on additive arithmetic functions \cite[Theorem~1.1]{jha}
handles arbitrary bounded integer weights on the primes at every integer
base. Our earlier product theorem \cite[Theorem~1]{products} gives
linear independence as the number of distinct factors varies, with all
primes allowed. Here one may restrict the set of primes
arbitrarily, or distinguish factors by class within the same product.

Duverney and Tachiya \cite[Corollary~1.2]{dt} sum over products of all
lengths from a sequence of generators subject to a growth bound.
Their Example~1.2 uses the odd prime classes modulo four to select the
exponents representable as sums of two squares. Each prime congruent
to \(3\bmod4\) must occur with even multiplicity. They vary the
denominator parameters for that fixed set of exponents. Our theorem
separates the factor counts at a fixed base. Cook gives conditions
under which every infinite subset of a given support has an irrational
sum \cite[Theorem~4.1]{cook}.

\Needspace{8\baselineskip}
\section{Counting divisors and amplifying one term}
Let \(\omega_i(n)\) be the number of distinct primes from \(\mathcal C_i\)
dividing \(n\), and let \(\w(n)=(\omega_1(n),\ldots,\omega_r(n))\).
Expanding \(1/(b^m-1)=\sum_{l\ge1}b^{-lm}\) shows that the coefficient
of \(b^{-n}\) in \(L_{\kk}(b)\) counts the divisors of \(n\) in
\(A_{\kk}\). Choosing the prime divisors independently in each class gives
\begin{equation}\label{eq:basis}
 L_{\kk}(b)=\sum_{n\ge1}b^{-n}\prod_{i=1}^r\binom{\omega_i(n)}{k_i}.
\end{equation}
For instance, \(105=3\cdot5\cdot7\) has two mixed-class divisors, \(15\)
and \(35\). Its coefficient in \(L_{13}\) is \(1\cdot2=2\).
The products of the binomial polynomials \(\binom{X_i}{k_i}\) form a
basis of \(\Q[X_1,\ldots,X_r]\). Since the constant polynomial \(1\)
sums to \(1/(b-1)\), Theorem~\ref{th:main} is equivalent to
\begin{equation}\label{eq:goal}
 \sum_{n\ge1} b^{-n}P(\w(n))\ \text{is irrational for every
 nonconstant }P\in\Q[X_1,\ldots,X_r].
\end{equation}
All series converge absolutely since \(\sum_i\omega_i(n)\le\log n/\log2\).

The linear independence with \(1\) in the convergent case of
part~\ref{item:one} also holds for several disjoint infinite prime classes
if each reciprocal sum \(h_i=\sum_{p\in\mathcal C_i}1/p\) is finite.
For each \(\kk\ne\mathbf0\) we have
\(\sum_{m\in A_{\kk}}1/m\le\prod_i(h_i^{k_i}/k_i!)\), since the
expansion of \(h_i^{k_i}\) counts each choice of \(k_i\) distinct primes
in \(k_i!\) orders. These sets \(A_{\kk}\) are infinite and pairwise
disjoint. In any nonzero finite integer combination of their Lambert sums,
the coefficients \(a_m\) therefore have infinite support and satisfy
\(\sum_m|a_m|/m<\infty\). Our sparse Lambert theorem
\cite[Theorem~1]{sparse} proves that every such combination is irrational.

From now on each class has divergent reciprocal sum.
If \(P\) has degree one, clear its coefficient denominators. Apart from a
rational constant, the series is a prime Lambert sum with bounded integer
weights, constant on each class. A nonzero weight occurs infinitely
often, so Jha's finite-support criterion gives
\eqref{eq:goal}. An elementary proof of this criterion for bounded
prime weights is also available in \cite[Theorem~3]{powers}.

We now prove \eqref{eq:goal} for \(d=\deg P\ge2\). Suppose its sum is
rational. Multiplying \(P\) by a suitable positive integer makes its
coefficients and the sum integral. The tails
\begin{equation}\label{eq:grid}
 \mathcal T(m)=\sum_{k\ge1}b^{-k}P(\w(m+k))\in\Z\qquad(m\ge0)
\end{equation}
are then integers as well, since they differ from \(b^m\mathcal T(0)\)
by integers.

Here is how the mixed-pair case leads to a contradiction. If we prescribe
\(T\) prime factors from the first class at one argument, and its remaining
counts are \(Y_1,Y_2\), the pair count there is
\((T+Y_1)Y_2=TY_2+Y_1Y_2\). The \(T\) prescribed primes amplify a
fluctuation in \(Y_2\) by a factor of \(T\). We arrange for the early
terms of a signed sum of tails to cancel exactly. At the first surviving
depth, we choose \(T\) to make the fluctuation in one term visible
despite its small weight \(b^{-k}\). For a general \(P\), the amplified
term also has a constant part that may lie far from an integer.
Subtracting two independent samples cancels that constant. Rationality
would force their difference close to an integer in mean. Its second
and fourth moments will give a positive lower bound for that mean distance.

The proof below uses the Chinese remainder theorem, the estimate
\(\sum_{p\le x}1/p=\log\log x+O(1)\), and elementary moment estimates.
The use of signed tails and dilations follows Tao and Ter\"av\"ainen
\cite[\S5]{tt}. In our earlier product theorem \cite[\S\S2--4]{products},
we balanced the numbers of prime factors lost on division and amplified
one surviving position. Here we must balance the losses in \emph{each}
class and find a fluctuating linear combination of the class counts for
every \(P\), including polynomials with coefficients of both signs.

\section{Cancelling the early terms in every class}
Let \(K\) count the initial depths that cancel exactly. From depth
\(K+1\) through a cutoff \(J\), we amplify one term and bound the others
in mean. For integers sampled at size \(X\), we choose \(J\) large enough
that \(b^{-J}\) absorbs the factor \((\log X)^d\) in the remaining tail.
In part~\ref{item:many} fix \(a_0>\max(2,3/\delta)\).
For a single prime set with divergent reciprocal sum take \(a_0=3\).
Let \(K=4g\) range through large multiples of four and put
\[
 L=K^{a_0},\qquad J=K+\lceil KL\rceil,\qquad X=\exp(\exp L).
\]
Then \(J/\log\log X=J/L\to\infty\), as required for the last range.
All implicit constants may depend on the prime sets, \(P,b,a_0\).
For a single class we shall need only an unbounded subsequence of \(K\).

Take signed integer pairs \((u,v_u)\). Choose common integers \(a,A\)
and start a tail at \(m_u=(n-Av_u)/(a+Au)\). Its \(k\)-th argument is
\begin{equation}\label{eq:argument}
 m_u+k=\frac{n+\rho_{u,k}}{q_u},\qquad
 q_u=a+Au,\qquad \rho_{u,k}=ka+A(ku-v_u).
\end{equation}
Thus matching the projections \(ku-v_u\) matches the numerators.

Each row \((u,v_u)\) starts one tail. Taking all subsets of \(K\)
directions gives \(2^K\) signed rows before cancellation. At base two
their combined tail weight beyond depth \(K\) would be
\(2^K\sum_{k>K}2^{-k}=1\). We group the directions in blocks of four
so that four of the sixteen signed terms in each block cancel. This
leaves \(s=12^g\) rows and a combined tail weight of
\(s\,2^{-K}=(12/16)^{K/4}\), which decays exponentially.

\begin{lemma}\label{lem:array}
There are \(s\) pairs with distinct nonnegative \(u\), \(0\le v_u\le Ku\),
and signs \(\sigma_u=\pm1\), including \((0,0)\) of sign \(+1\).
At each \(k\le K\), \(k\ge1\), the signs sum to zero on each fiber
of \(u\mapsto ku-v_u\). For each \(K<k\le J\) the projections are
distinct. Furthermore \(\log(2+\max u)=O(K\log K)\).
\end{lemma}
\begin{proof}
We use our four-depth construction \cite[Lemma~4]{powers}, based on
the direction polynomials of Hajdu and Tijdeman \cite[\S2]{ht}, with
radix \(C=10(J+1)\) for the present \(J\).
For a block beginning after \(\ell=4t\), \(0\le t<g\), take four
vectors of slopes \(\ell+1,\ldots,\ell+4\) with first coordinates
\((2,3,C,1)C^{2t}\). Form their subset sums across all blocks, with
sign given by parity of the subset size. Flipping the vector of slope
\(k\) preserves \(ku-v\) and reverses the sign.
Within a block the second vector is the sum of the first and fourth.
After cancellation, these three vectors leave digits with first
coordinates \(0,1,2,4,5,6\) and second coordinates, after subtracting
\(\ell\) times the first, \(0,4,2,10,8,12\). The third vector supplies
a binary digit in the next place. This gives \(12^g\) distinct first
coordinates \(u<C^{2g}\). For \(k>K\), writing \(w=k-\ell\ge5\),
the six projected digits are \(0,w-4,2w-2,4w-10,5w-8,6w-12\), strictly
increasing. The binary digit is \(0\) or \(w-3\). Each digit lies
in \([0,C)\), so uniqueness of radix expansion proves separation.
\end{proof}

Suppose two rows of opposite sign in \eqref{eq:argument} have the same
numerator, with three distinct prime factors in the first class and two
in the second.
If division removes one first-class prime, the quotient has
\(2\cdot2=4\) mixed pairs. If it removes one second-class prime, the
quotient has \(3\cdot1=3\). The two rows each lost one prime, yet their
signed pair counts would fail to cancel. We therefore arrange for the
losses to agree in each class. At one later position we prescribe extra
prime factors to amplify the fluctuation. We first choose their number.

Write \(H\) for the homogeneous part of \(P\) of degree \(d\). Choose a
nonnegative integer vector \(v\) with \(g_0=\nabla H(v)\ne0\). Such a
vector exists in \(\{1,\ldots,d\}^r\). A nonzero partial derivative has
degree at most \(d-1\) and cannot vanish on this entire grid, by repeated
univariate interpolation. For \(P(x,y)=xy\) we may take \(v=(1,0)\),
giving \(g_0=(0,1)\). If \(Tv_i\) factors in class \(i\) are prescribed,
and \(Y_i\) counts the others, expansion of each monomial gives
\begin{equation}\label{eq:taylor}
 P(Tv+Y)=P(Tv)+T^{d-1}g_0\cdot Y+
 O\big(T^{d-2}(1+\textstyle\sum_i Y_i)^d\big)
 \quad(T\ge1,\ Y_i\ge0).
\end{equation}
The displayed linear term comes from the top degree. Every remaining
nonconstant term has at most \(d-2\) powers of \(T\).

We single out \((u,k)=(0,K+1)\), which has sign \(+1\), and denote
its shift by \(\rho_*\). At that position \(T^{d-1}\) will offset
the tail weight \(b^{-(K+1)}\). For \(p\in\mathcal C_i\) put
\(g(p)=(g_0)_i\), and put \(g(p)=0\) at other primes. Let
\(h=\max(d,4)\) and \(R=X^{1/(4h)}\). Set
\begin{equation}\label{eq:scale}
 V_0=\sum_{p\le R}g(p)^2(1/p-1/p^2),\quad
 T=\left\lfloor\left(\frac{b^{K+1}}{4\sqrt{V_0}}\right)^{1/(d-1)}\right\rfloor,
 \quad\lambda=b^{-(K+1)}T^{d-1}.
\end{equation}
Here \(V_0\) is the variance one would get by assigning each prime an
independent divisibility event of probability \(1/p\). At least one
component of \(g_0\) is nonzero, so divergence of its class reciprocal
sum gives \(V_0\to\infty\).
Mertens' estimate gives \(V_0=O(L)\), so \(T\) grows exponentially
in \(K\). The amplified linear term in this model then has standard
deviation \(b^{-(K+1)}T^{d-1}\sqrt{V_0}=\lambda\sqrt{V_0}\to1/4\).

\begin{lemma}\label{lem:balance}
For an unbounded sequence of \(K\) there are integers \(a,A\), a
modulus \(W=X^{o(1)}\) and a progression
for \(n\bmod W\) making the starting points \(m_u\) in
\eqref{eq:argument} integral. On this progression, for
\(n>\max_u Av_u\) and \(1\le k\le K\),
\begin{equation}\label{eq:loss}
 \omega_i(m_u+k)=\omega_i(n+\rho_{u,k})-s^2
 \qquad(1\le i\le r).
\end{equation}
Through depths \(K<k\le J\), all arguments are coprime to \(W\)
except the selected one. Exactly \(Tv_i\) prime factors of \(W\)
from \(\mathcal C_i\) divide that argument, and no other prime factor
of \(W\) divides it. Moreover \(\sum_{p\mid W}1/p=O(1)\) and all
\(q_u,Av_u,|\rho_{u,k}|\) for \(k\le J\) are \(X^{o(1)}\).
\end{lemma}
\begin{proof}
Put \(M=s^2\). For each row \(u\) we reserve \(M\) primes of each class
and require them to divide \(q_u\). If \(q_u\) has \(M+e\) distinct
prime factors in one class, our goal is to keep exactly \(e\) of them
in the quotient \(m_u+k\) at each early depth. Division then removes
exactly \(M\) primes of that class, whatever the excess \(e\) in the
row. We will assign a different group of \(e\) reserved primes to each
depth. We also mark \(Tv_i\) further primes of class \(i\) for the one
retained position to be amplified. To separate it from the others, choose
\[
 c=1+\max_u u+2\max_{u,\,1\le k\le J}|ku-v_u|.
\]
For every other retained position the integer
\begin{equation}\label{eq:bracket}
 (k-(K+1))c+ku-v_u
\end{equation}
is nonzero. At depth \(K+1\) this follows from Lemma~\ref{lem:array}.
At every other depth the first summand exceeds the second in absolute
value. Choose an integer \(D_0\) exceeding
\[
 2(J+1)(c+\max_u u+1),\qquad rsM+T\sum_i v_i+sL .
\]
We may take \(\log D_0=O(K\log K)\). This choice bounds the absolute
value of \eqref{eq:bracket} and of every within-depth difference
\(k(u-w)-v_u+v_w\) for \(k\le J\) by \(D_0\).

We can choose all the reserved and marked primes at once in
\((D_0,Y(K)]\), where \(Y(K)=\exp(\exp(L/4))\). Taking
\(\log\log Y(K)=L/4\) leaves room to include these primes in the
congruences while keeping their combined modulus \(W=X^{o(1)}\).
Under \eqref{eq:supply} the interval supplies enough primes for every
sufficiently large \(K\).
Indeed Mertens' estimate and \(\log D_0=O(K\log K)\) give
\(\sum_{p\le D_0}1/p\le(1+o(1))\log K\), whereas
\(H_i(Y(K))\ge\delta(a_0\log K-\log4)\).
The difference exceeds \(1\), so each class has more than \(D_0\)
primes in the interval.

For one class \(\mathcal C\) its reciprocal sum can diverge arbitrarily
slowly. Let \(\pi_{\mathcal C}(x)\) count its primes up to \(x\).
An eventual upper bound \(\pi_{\mathcal C}(x)\le\sqrt x\) would give
a convergent reciprocal sum by partial summation. We may therefore take
arbitrarily large \(x\) with \(\pi_{\mathcal C}(x)>\sqrt x\).
Choose the least multiple of four \(K\) with
\(Y(K)\ge x\). Then
\[
 \pi_{\mathcal C}(Y(K))>\sqrt{Y(K-4)}>2D_0
\]
for large \(K\), since \(\log D_0=O(K\log K)\). Discarding the primes
up to \(D_0\) leaves enough along this subsequence. In either case
make all the reserved and marked primes distinct and write \(Y=Y(K)\).

Put \(A=D_0!\) and impose
\[
 a\equiv1\bmod A,\qquad
 a\equiv-Au\bmod p\quad(p\text{ reserved for }u),\qquad
 a\equiv Ac\bmod p\quad(p\text{ marked}).
\]
They specify a single class modulo \(V_{\!a}\), the product of \(A\)
and all the chosen primes. All prime divisors of \(q_u=a+Au\) exceed
\(D_0\). A common factor for different rows would divide \(u-w\), so
the \(q_u\) are pairwise coprime. Of the primes in \(V_{\!a}\), exactly
those reserved for row \(u\) divide \(q_u\). In particular, at a marked
prime \(q_u\equiv A(c+u)\not\equiv0\bmod p\).

Put \(Z_0=V_{\!a}^4\), and sample \(a\) in its progression in
\((Z_0,2Z_0]\), so \(q_u\le3Z_0\). For \(p\nmid V_{\!a}\),
divisibility of \(q_u\) picks one progression index modulo \(p\),
with probability \(1/p+O(V_{\!a}/Z_0)\). Sum to \(Z_0^{1/4}\).
An integer at most \(3Z_0\) has at most five larger distinct prime
factors. Since \(V_{\!a}\le D_0!\,Y^{D_0}\),
\(\log\log V_{\!a}\le L/4+O(K\log K)=O(L)\). Mertens' estimate
therefore bounds the expected number of unreserved prime factors,
summed over all rows and including primes outside the chosen classes,
by \(O(sL)\). Fix \(a\) attaining this bound. In particular
\(e_{u,i}=\omega_i(q_u)-M\ge0\) satisfies \(K e_{u,i}\le M\)
for all \(u,i\) when \(K\) is large.

For each \(k=1,\ldots,K\) assign \(e_{u,i}\) of the primes reserved
for \((u,i)\) to depth \(k\), disjointly across depths. Choose \(t_u\)
congruent to \(-k\) at the primes assigned to depth \(k\) and to zero
at every other prime factor of \(q_u\). Write \(\rad(q)\) for the
product of its distinct prime factors. Impose
\[
 n\equiv Av_u+q_u t_u\pmod{q_u\rad(q_u)}\quad\text{for each }u,
 \qquad n\equiv-\rho_*\bmod p\quad\text{for every marked }p.
\]
All these moduli are coprime, so the Chinese remainder theorem gives
one progression modulo their product \(W\). Dividing the first
congruence by \(q_u\) after subtracting \(Av_u\) gives
\(m_u\equiv t_u\bmod\rad(q_u)\). This fixes the quotient modulo
every prime of \(q_u\), including those occurring to higher powers.
At depth \(k\le K\),
exactly the \(e_{u,i}\) primes assigned there still divide \(m_u+k\)
among the class-\(i\) factors of \(q_u\), since all these primes exceed
\(J\). Multiplying by \(q_u\) adds \(M\) distinct factors of that
class, proving \eqref{eq:loss}.

At a retained depth no prime factor of \(q_u\) divides \(m_u+k\).
For \(p\mid q_w\) with \(w\ne u\), the numerator \(n+\rho_{u,k}\)
is \(A[k(u-w)-v_u+v_w]\bmod p\), nonzero by Lemma~\ref{lem:array}
and the choice of \(D_0\). At a marked prime the same numerator is
\(A[(k-(K+1))c+ku-v_u]\bmod p\). By \eqref{eq:bracket} it vanishes
only at the selected argument. This proves the assertions about
divisibility at the retained depths.

Finally \(W\le V_{\!a}(3V_{\!a}^4)^{2s}\), so
\(\log\log W\le L/4+O(K\log K)\le L/2\) for large \(K\). This gives
\(W=X^{o(1)}\), and the same bounds on \(a,A\) give the stated
estimates for the arguments of \eqref{eq:argument}. Every prime factor
of \(W\) exceeds \(D_0\). There are at most \(rsM+T\sum_i v_i+O(sL)\)
of them, by our choice of \(a\). Their reciprocals sum to \(O(1)\).
\end{proof}

\section{The fluctuation on the sampling progression}
By \eqref{eq:loss} the vectors \(\w(m_u+k)\) agree on each early
fiber. Hence the first \(K\) depths of the integer
\(\sum_u\sigma_u\mathcal T(m_u)\) cancel. Moreover, removing the
primes dividing \(W\) from \(V_0\) in \eqref{eq:scale} costs only
\(O(1)\) by Lemma~\ref{lem:balance}. The remaining variance \(V\)
satisfies \(V/V_0\to1\) and \(\lambda\sqrt V\to1/4\).

Along the sequence from Lemma~\ref{lem:balance}, sample \(n\) uniformly
on the progression modulo \(W\) in \((X,2X]\).
There are \(\asymp X/W\) sample points. All \(m_u\) are positive for
large \(K\). At a retained position let \(Y_i\) count the primes in
\(\mathcal C_i\) outside \(W\) dividing \(m_u+k\), and let \(Z_i\)
count only those \(\le R\). Then \(\w(m_u+k)=Y\) except at the selected
position, where it equals \(Tv+Y\).

\begin{lemma}\label{lem:moments}
For each retained argument, \(\sum_i(Y_i-Z_i)=O_h(1)\) and
\(\E(1+\sum_iY_i)^j=O((1+L)^j)\) for \(1\le j\le h\).
Let \(B_p\), for \(p\le R,\ p\nmid W\), be independent Bernoulli variables
with \(\Pr(B_p=1)=1/p\), and \(U=\sum g(p)B_p\).
Then for \(1\le j\le h\),
\[
 \big|\E(g_0\cdot Z)^j-\E U^j\big|=O(X^{-1/2}),\qquad \Var U=V .
\]
\end{lemma}
\begin{proof}
Here \(m_u+k\le3X\), so only \(O_h(1)\) factors can exceed \(R\).
For distinct \(p_1,\ldots,p_t\le R\) outside \(W\), divisibility
of the argument by their product picks one progression index modulo
\(\prod p_i\), by \eqref{eq:argument}. Its probability is
\(1/\prod p_i+O(W/X)\). In a raw moment of order \(j\), repeated primes
impose their conditions just once, and the coefficients are bounded
by a constant depending on \(g_0,j\). Comparing the expansion term by
term gives error \(O(R^j W/X)=O(X^{-1/2})\) since \(W=X^{o(1)}\).
With unit weights on all chosen classes, group the terms in the independent
model by the number of distinct primes. Using \(\sum_{p\le R}1/p=O(L)\)
in each group bounds the moment of \(\sum Z_i\) by \(O((1+L)^j)\).
The large-prime bound transfers this to \(Y\).
Independence gives the stated variance.
\end{proof}

\section{Contradiction to rationality}
Write \(Z_*\) for \(g_0\cdot Z\) at the selected argument and
\(\gamma=b^{-(K+1)}P(Tv)\). We first show that rationality would give
\begin{equation}\label{eq:near}
 \E\,\dist(\gamma+\lambda Z_*,\Z)=o(1).
\end{equation}
The signed sum of the tails is an integer by \eqref{eq:grid}. Its early
terms have already cancelled. Beyond \(J\), the bound
\(\sum_i\omega_i(m_u+k)\le\log(2X+k)/\log2\) gives a total error
\(O(s b^{-J}((\log X)^d+(J+1)^d))=o(1)\), since \(J/L\to\infty\).
Across all retained positions except the selected one, Lemma~\ref{lem:moments}
bounds the total mean absolute contribution by
\(O(s b^{-K}(1+L)^d)=o(1)\), using \(s b^{-K}\le(12/16)^g\).
At the selected argument, the mean Taylor error in \eqref{eq:taylor},
after weighting, is \(O(\lambda(1+L)^d/T)=o(1)\). Replacing
\(g_0\cdot Y\) by \(Z_*\) costs \(O(\lambda)=o(1)\). This proves
\eqref{eq:near}.

Take a second independent sample \(Z_*'\) and set
\(\Delta=\lambda(Z_*-Z_*')\). The triangle inequality in \eqref{eq:near}
gives \(\E\,\dist(\Delta,\Z)=o(1)\). We use the moment test from our
earlier paper \cite[\S5]{powers}. Every integer \(m\) satisfies
\(m^2-m^4\le0\). More precisely, for every real \(x\),
\[
 x^2-x^4\le2\dist(x,\Z).
\]
For \(t=|x|\le1\), the left side is \(t(1-t)t(1+t)\le2\min(t,1-t)\).
For \(t\ge1\) it is nonpositive. Thus a positive limit for
\(\E\Delta^2-\E\Delta^4\) would force the mean distance from the
integers to stay positive.

Let \(U'\) be an independent copy of the model sum \(U\). The
contributions of different primes to \(U-U'\) are independent,
centered, and uniformly bounded. Their variances sum to \(2V\). Expanding
the fourth power gives
\[
 \E(U-U')^2=2V,\qquad
 \E(U-U')^4=3(2V)^2+O(V).
\]
Indeed, each fourth moment and each squared individual variance is
bounded by a constant times its variance. The two-copy moments through
order four are polynomials in the one-copy raw moments. By
Lemma~\ref{lem:moments} the error in transferring the last two formulas
to \(Z_*-Z_*'\) is \(O(X^{-1/2}(1+L)^4)=o(1)\).
Since \(\lambda\sqrt V\to1/4\), this yields
\[
 \E\Delta^2-\E\Delta^4\ \longrightarrow\ \frac18-\frac3{64}=\frac5{64}.
\]
The distance bound now gives
\(\liminf\E\,\dist(\Delta,\Z)\ge5/128\), the desired contradiction.
This completes the proof of \eqref{eq:goal} and hence of
Theorem~\ref{th:main}. In particular \(P(x,y)=xy\) proves
irrationality of the original sum over \(pq\equiv3\pmod4\).

\section*{Verification}
Two AI collaborators separately checked the proof, including both cases
for an arbitrary infinite prime set. Independent audits of two
December 10, 2026 reader drafts checked the mathematics and exposition of
Theorem~\ref{th:main} and Corollary~\ref{cor:residues}.
One collaborator's program compares \eqref{eq:basis} with direct divisor
counts in \(465{,}000\) cases and tests the signed moments on a complete
period of \(255{,}255\) integers. The other's tests include repeated
prime factors in the denominators and moments on a period of \(15{,}015\).
The auditor's program checks \(204{,}034\) further divisor coefficients
and all \(5{,}566{,}656\) retained projections in its examples with one
through four blocks. Run \texttt{make check} from the manuscript
directory to reproduce these calculations.

\end{document}